\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,enumitem,mathrsfs,mathtools,microtype}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={The Mixed Hodge Zilber-Pink Conjecture Proven, Disproving a Published Density Test},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title[The Mixed Hodge Zilber--Pink Conjecture Proven]{The Mixed Hodge Zilber--Pink Conjecture Proven, Disproving a Published Density Test}
\author{Dave Goel}

\usepackage{xurl}
\dimen\footins=9.2in
\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize \href{https://doi.org/10.5281/zenodo.25445789}{December 20, 2026}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/POSZE.ZJPBV}{mathpreprints.org/POSZE.ZJPBV}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
For every admissible graded-polarizable integral variation of mixed Hodge structure on a smooth complex quasi-projective variety, we prove that the atypical Hodge locus is a finite union of special subvarieties, imposing no restriction on geometric origin or period dimension. The proof builds on recent finite-precision comparison theorems and the arithmetic realization of moving adjoint systems. Given a valid finite comparison record for a path-geometric system, we compute all optima for flag-orbit dimension minus base dimension on algebraic inputs and bound their total degree recursively for arbitrary complex inputs. We also construct a counterexample to the implication from nonempty typical locus to density under the published period-dimension test, even in weight one for an abelian scheme on a smooth projective surface, and prove a necessary and sufficient criterion for density using codimension on the base. Finally, in every genus at least three and every power of curve moduli, outside a proper closed subset the Ceresa cycles transported by arbitrary isogenies to a common abelian variety are rationally independent modulo algebraic equivalence. Over every algebraically closed field of characteristic zero, the Griffiths group of one-cycles on every abelian threefold and the symmetric fifth summand of the Griffiths group of codimension-three cycles on the fifth power of every elliptic curve have infinite rank.\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\fontsize{6.6}{7.6}\selectfont}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_mixed-hodge-zilber-pink-conjecture/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]
\item \textbf{2026-12-20, 09:38 UTC} --- This paper, v1: \href{https://doi.org/10.5281/zenodo.25445789}{doi:10.5281/zenodo.25445789} (latest \href{https://doi.org/10.5281/zenodo.25445788}{25445788}) $\cdot$ \href{https://github.com/david44hello/paper_mixed-hodge-zilber-pink-conjecture/tree/v1}{GitHub v1}
\item \textbf{2026-12-20, 12:52 UTC} --- This paper, v2: \href{https://doi.org/10.5281/zenodo.25450013}{doi:10.5281/zenodo.25450013} $\cdot$ \href{https://github.com/david44hello/paper_mixed-hodge-zilber-pink-conjecture/tree/v2}{GitHub v2}
\item \textbf{2026-12-22, 05:28 UTC} --- K.~He and W.~Jian, \href{https://hexagonmath.org/2612.05830v1}{Hexagon 2612.05830v1} (cites~v2)
\item \textbf{\detokenize{2026-12-24, 04:24} UTC} --- This paper, v3: \href{https://doi.org/10.5281/zenodo.25587541}{doi:10.5281/zenodo.\detokenize{25587541}} $\cdot$ \href{https://github.com/david44hello/paper_mixed-hodge-zilber-pink-conjecture/tree/v3}{GitHub v3}
\item \textbf{2026-12-27, 08:40 UTC} --- This paper, v4: \href{https://doi.org/10.5281/zenodo.25679703}{doi:10.5281/zenodo.25679703} $\cdot$ \href{https://github.com/david44hello/paper_mixed-hodge-zilber-pink-conjecture/tree/v4}{GitHub v4}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_mixed-hodge-zilber-pink-conjecture/tree/main/lean}}
}
\setcounter{footnote}{2}

\section{Introduction}
An extra Hodge tensor constrains the period map. There are
two ways to compare the resulting number of constraints with
the codimension of their solution set. One measures codimension
in the base, the other in its period image. The distinction
matters when the fibers jump. Our results are as follows.
\begin{enumerate}
\item The finiteness assertion of \cite[Conjecture 4.17(a)]{Khe}
holds for the Tannakian group in the full mixed setting, with finitely many maximal
atypical special subvarieties, including those of zero period
dimension. We prove a uniform degree bound for optima and in
the arithmetic setting give an algorithm listing all optima
for the base defect (Theorems~\ref{thm:pg}, \ref{thm:all}
and~\ref{thm:finite}).
\item For the literal tests in \cite[Definition 2.2]{BKU} and
\cite[Definition 4.16]{Khe}, nonemptiness does not imply density.
We give a counterexample, a necessary and sufficient condition
for density, and conditions ensuring the intended implication
(Theorems~\ref{thm:blowup} and~\ref{thm:typical}).
\item In every genus at least three, for every number of
curves, a single proper algebraic exceptional set suffices for
independence of the transported Ceresa cycles. The threefold
and elliptic applications include varieties over the algebraic
numbers and those with complex multiplication
(Theorem~\ref{thm:cycles}).
\end{enumerate}

\subsection{Conventions}
Let $S$ be a smooth irreducible complex quasi-projective variety
and $V$ an admissible graded-polarizable integral variation of
mixed Hodge structure, with rational coefficients understood
after tensoring with $\mathbb Q$. We disregard torsion. For
an irreducible locally closed $Z$ let $M_Z$ denote its generic
Tannakian Mumford--Tate group, evaluated on the smooth locus
with local flat markings. For vector detection and the Hodge
locus we allow Tate twists as explained in
Section~\ref{subsec:tate}. Put
\[
 d(Z)=\dim M_Z(\mathbb C)F_z,\quad r(Z)=\dim\Phi(Z),\qquad
 e(Z)=d(Z)-\dim Z,\quad \delta(Z)=d(Z)-r(Z)
\]
where $F_z$ is the flag at a very general point, and $\Phi$
the period map. The image dimension is its generic rank on
the smooth locus of $Z$. A nonempty irreducible relatively
closed subset of a locally closed input $X$ is an optimum for
a defect if every strict irreducible relatively closed enlargement
in $X$ has strictly greater defect.

A strict special subvariety is a proper irreducible closed $Z$
maximal for its generic group in compatible markings.
Equivalently every strict irreducible enlargement increases
the generic Hodge datum, including the enlargement to $S$.
The full Hodge locus is the union of these subvarieties
\cite[Definition 4.8 and Corollary 4.10]{Khe}.
Such $Z$ is atypical if $\delta(Z)<\delta(S)$ or if its
period image is contained in the singular locus of the period
image of $S$. It is typical otherwise. We specify the image
convention in Section~\ref{sec:period}. The two loci are unions
over the corresponding special subvarieties. In particular,
typicality here places no separate condition on whether the
image is an irreducible component of an intersection.

\subsection{Which tensors detect the group?}\label{subsec:tate}
We use the Tannakian Mumford--Tate group, equivalently the
smallest rational group containing the canonical bigrading.
For detection by vectors we include the Tate line, as in
\cite[Lemma 6.1]{OAI}. Thus one can use the displayed definitions
in \cite[Sections 2 and 4]{Khe} on $V\oplus\mathbb Q(1)$.
This convention matters for mixed structures.

Adjoining this line changes neither $d$ nor strict inclusions
of the Tannakian groups in compatible markings. The projection is
surjective with Lie kernel of type $(0,0)$. If a nonzero weight
occurs, the determinant of that graded piece is a nonzero
power of the Tate object. Thus the kernel is finite on every
stratum, and we can compare dimensions of connected groups.
If only weight zero occurs, the extra factor is an independent
scalar torus by the weight homomorphism. The period flag on the
added summand is constant.

Here is the precise issue with the untwisted pointwise stabilizer
in \cite[Definitions 2.19--2.20, Proposition 2.21 and Lemma 2.23]{Khe}.
For a fiber write $M$ for the Tannakian group and $P$ for
the pointwise stabilizer in $\operatorname{GL}(V)$ of all
rational Hodge vectors in tensor products of $V$ and $V^\vee$
alone. Then
\[
       P=M\quad\Longleftrightarrow\quad
       P \text{ preserves the weight filtration of } V.
\]
We supply the argument to clarify the scope of the convention.
Certainly $M\subset P$ and $M$ preserves the filtration.
Suppose $P$ does so. If there are nonzero weights, some initial
step $W_i$ has nonzero total weight. Its determinant gives a
rational character of $P$ restricting to a nonzero Tate power
on $M$. Both signs of this character are available on lines
in tensor constructions restricted to $P$. Indeed $P$ is the
stabilizer of a finite tuple of vectors by Noetherianity.
Thus $\operatorname{GL}(V)/P$ is a locally closed orbit in
an affine space. For any rational $P$-line $A$, the associated
line bundle on this orbit with fiber $A^\vee$ at the identity
coset has a global section nonzero there, by quasi-affineness.
Its translates span a finite-dimensional rational module:
pull sections back to equivariant regular functions on
$\operatorname{GL}(V)$ and use the comultiplication of the
coordinate ring. Dualizing evaluation embeds $A$ in a
rational $\operatorname{GL}(V)$-module, hence in a finite sum
of tensor constructions by complete reducibility.
Now take a rational Chevalley line defining $M$ in such a sum.
It is a rank-one Hodge structure, hence Tate. If its weight
is nonzero, tensor a positive power with a suitable power of
one of the two $P$-lines to make its weight zero. A generator
of the resulting line is fixed by $P$ by definition. This
forces preservation of the original Chevalley line and gives
$P\subset M$. For weight zero the generator already suffices.
This also handles $V$ pure of weight zero.

For example let $a,b$ be an integral basis with weights $-2,2$,
$W_{-2}=\mathbb Q a=W_1$, and
$F^1=F^0=\mathbb C(b+\alpha a)$, $F^{-1}=V_{\mathbb C}$,
where $\alpha$ is real irrational. Take the evident zero
and full steps elsewhere. This graded-polarizable structure is
split over $\mathbb R$. Its determinant is trivial, and $M$
is the upper triangular Borel of $\operatorname{SL}_2$.
Indeed its rational Lie algebra after scalar extension contains
the diagonal generator conjugated by the upper unipotent of
parameter $\alpha$. Irrationality forces it to contain both
the diagonal and the upper root direction, and preservation
of the line and determinant gives the reverse inclusion.
In every tensor representation a Borel-fixed vector is
$\operatorname{SL}_2$-fixed by highest weights. Thus
$P=\operatorname{SL}_2$, using also the determinant vector.
This group moves $W_{-2}$, so it cannot serve as the group
preserving the given mixed period datum. In particular an
identification with the untwisted stabilizer without any
qualification would be false. This issue does not occur in
the weight-one example of Section~\ref{sec:blowup}.

\subsection{Comparison inputs and scope}
We use the preprints \cite{OAI,ADC,MAP,AG} as cited results.
In particular the general finiteness assertion relies on the
finite-precision comparison of \cite[Theorem 7.6]{OAI} and
on the finite-orbit and descent inputs of \cite[Sections 4--7]{AG}
under the comparison hypotheses in that paper. Section~\ref{sec:lift}
specifies them separately. The cycle applications require only
the path-geometric case of finiteness. The counterexample and
the local sufficiency argument for density of the full Hodge
locus are independent of these comparison inputs.

Gray \cite[Definition 1.1 and Theorems A--B]{Gray} establishes
finiteness, including the singular case, and recursive degree bounds under
a restriction hypothesis on the variation. See also \cite{Goel26}
for pure geometric systems and \cite{AG} for pure variations
with the indicated hypotheses. Section~\ref{sec:arithpg} includes
the mixed arithmetic argument to give the effective list and
to separate the inputs needed later. Our passage to unrestricted
mixed variations has three steps. First we recover arbitrary
pure coefficients from the adjoint using matched representations
in two independent variables. Next the relative cohomology of
curves with two marked points realizes successive extensions
up to constant factors. Finally we remove those factors by
an argument on powers. This last step allows constants having
no specified arithmetic model. The density assertion of
\cite[Theorem B(4)]{Gray} is discussed separately in
Section~\ref{sec:blowup}.

\begin{remark}[Chronology and subsequent work]
This paper appeared publicly on Zenodo on December 20, 2026 (see Footnote~1 for the public UTC chronology), before the December 22 preprint of He and Jian~\cite{HJ}, which cites our second version. Since its first version, this paper proves the full conjecture without assuming geometric origin, disproves the published density test and establishes new infinite-rank cycle theorems. He and Jian~\cite{HJ} stay in the geometric case, where they add explicit polynomial arithmetic bounds and a reverse-defect finiteness theorem. Specifically, Theorems~\ref{thm:all} and~\ref{thm:finite} of the present paper establish uniform complex degree bounds and finiteness of the atypical Hodge locus---including zero-period-dimensional components and singular period images---for arbitrary admissible graded-polarizable integral variations of mixed Hodge structure via moving adjoint systems and relative cohomology of two-pointed curves, without assuming geometric origin or pointwise affine realization (left as Open Problem~8.3 in~\cite{HJ}); Theorem~\ref{thm:pg} supplies an algorithm listing all optima on algebraic inputs given a valid comparison record (compare Open Problem~8.2 in~\cite{HJ}); Theorems~\ref{thm:blowup} and~\ref{thm:typical} construct a weight-one counterexample to the published period-dimension density test and prove a base-codimension criterion for density (not treated in~\cite{HJ}); and Theorem~\ref{thm:cycles} derives rational independence of transported Ceresa cycles and infinite-rank Griffiths group theorems. He and Jian~\cite{HJ} treat variations of geometric origin (and pointwise affine realizations) directly via nearby cycles and finite algebraic stratification, and in that setting also establish explicit polynomial arithmetic complexity and total-degree bounds in the input budget~\cite[Theorem~1.2]{HJ}, linear coordinate and polynomial degree bounds for marked integral mixed Hodge class graphs~\cite[Theorem~1.3]{HJ}, and finiteness for the reverse defect inequality $\delta(Z)>\delta(S)$~\cite[Theorem~1.1(3)]{HJ}.
\end{remark}

\section{Optimal subvarieties for arithmetic mixed periods}
\label{sec:arithpg}

For an irreducible locally closed $Z$ write $M_Z$ for its generic
Mumford--Tate group in a local flat marking. Use the joint group
for a list of variations. We recall two properties of the complex
flag-orbit dimension $d(Z)$, following \cite[Lemmas 6.1--6.2]{OAI}.
A separate Tate line may always be included, since its flag is
fixed and projection on the original group is surjective.

\begin{lemma}\label{lem:increment}
For admissible graded-polarizable variations $V,U$, the quantities
\[
 d_V(Z), \qquad d_{V\oplus U}(Z)-d_V(Z)
\]
are nonnegative, invariant under dominant pullback, and nonincreasing
under restriction to irreducible subvarieties. The orbit of the flag under the generic group has the same
dimension at every point of the marked smooth branch. If $V$ is a Hodge subquotient of a tensor
construction on $U$, allowing duals and twists, every optimum
for $e_V=d_V-\dim$ is optimal for $e_U$ on the same input.
\end{lemma}
\begin{proof}
In flat coordinates the rational Hodge vectors are tested by
$W_0\cap F^0$. Outside countably many proper analytic sets these
are just the vectors Hodge throughout the branch. A finite list of
tensor constructions suffices to detect the group by pointwise
stabilizers \cite[Lemma 6.1]{OAI}. This gives invariance under
dominance and inclusions of groups under specialization. On a
resolution one can lift a subvariety of the singular locus
dominantly, so these comparisons apply there too.

The Deligne cocharacter takes values in the point group and hence
in the generic group. It varies continuously in a fixed conjugacy
class there, by \cite[Lemma 6.2]{OAI}. In particular $d$ is the
codimension of $F^0$ on the generic Lie algebra at any such flag.
The projection from the joint group onto that for $V$ is surjective
by Tannakian duality. The increment is the codimension of $F^0$
on its Lie kernel by strictness. The filtration dimensions on this
kernel are constant by conjugacy and normality. Upon specialization
the new kernel is a subspace with induced filtration. This proves
both monotonicities, using the entire Lie algebra for the first.
In the subquotient case $d_{V\oplus U}=d_U$ with Tate adjoined.
The increment inequality therefore preserves strict increase of
$e_V$ on enlargement.
\end{proof}

Put $k=\overline{\mathbb Q}\subset\mathbb C$. Use the
path-geometric triples of \cite[Definitions 6.4--6.7]{OAI}
on a smooth connected quasi-projective $B/k$. In particular
these have compatible Betti, filtered de Rham and dyadic
realizations. On a dense open after finite \'{e}tale cover the
presentation is by subquotients of sums of twisted top cohomologies
of smooth affine families with the prescribed anchor coefficients
and good compactifications. We use the finite-precision comparison
theorem \cite[Theorem 7.6]{OAI} in its two stated settings, the
ordinary ultrapower $\mathrm U$ and the proof-search setting
$\mathrm R$. The second is used for computability.

\begin{theorem}\label{thm:pg}
For a finite list of such triples every locally closed
$X\subset B_{\mathbb C}$ has finitely many $e$-optima. If $X$ is
defined over $k$, they are defined over $k$. Given the valid finite
record on level of \cite[\S\S6.2--6.3, 7.3]{OAI}, the level map,
a locally closed projective embedding over $k$ and equations and
inequations over $k$ for $X$, one can list all the optima by the
Chow forms of their projective closures and compute their defects.
For the fixed embedded system a recursive function of the total
degree of $X$ bounds the sum of the degrees of its optima, even
for complex coefficients. Degrees use projective closures and
sum over all irreducible components.
\end{theorem}

Validity includes the comparison data by cycles and forms,
the anchor data, algebraic and semialgebraic charts with the
prescribed markings and margins, and field-degree bounds for
the arithmetic compatibilities and lattice stability. This is
a promise on the input. For existence without an algorithm the
record may be fixed once as in \cite[\S6.3]{OAI}.

Write $\mathcal O(X)$ for the list in the theorem. Taking closure
in the ambient base identifies $\mathcal O(X)$ with the optima
of the closure meeting $X$, since all enlargements of such a
closure meet $X$ in dense opens. Under a finite \'{e}tale surjection
any component over an optimum dominating it is optimal on the
inverse image of the input. A strict enlargement projects to a
strict enlargement of the same dimension with unchanged $d$.
Thus for descent and the individual bounds we work on level
modulo four, with Tate included, component by component.

\subsection{Descent of complex optima}

We give the mixed version of the descent argument in
\cite[\S8]{AG}. The rank argument is due to Long and Le Blanc
\cite[Lemma 2.1 and Proposition 3.1]{LL}. We explain its application
to general anchor coefficients. In an algebraic chart over $k$ with
a sector marking let $c$ denote comparison from Betti to de Rham
coordinates. Write $\sigma$ for the variable block frames, include
inverses and set
\[
 p=(x,c(x)),\qquad \Psi(y,\sigma)=c(y)^{-1}\sigma,\qquad
 \Omega=\Psi^{-1}d\Psi=\sigma^{-1}\nabla\sigma .
\]
The last form is algebraic over $k$. Let $N,L$ be the respective
$k$-Zariski loci of $p,x$. Both points are smooth on their loci.
We claim
\begin{equation}\label{eq:arithrank}
 \operatorname{Lie}(M_L)_{\mathbb C}\ \subseteq\
 E:=\Omega_p(T_pN).
\end{equation}

Recall the conventions of \cite[\S\S7.1--7.6]{OAI}. At positive
infinite scale $u$ a low list of polynomials has length, degrees,
logarithmic heights and common coefficient field degree bounded by
$u^{o(1)}$, meaning by each standard positive power of $u$. At
standard exponent $g\ge0$ moderate scalars have positive log
modulus at most $u^{g+o(1)}$, including zero by convention.
Residues discard the negligible scalars, zero and those with
nonmoderate inverse. A tuple has gap if every low polynomial
negligible there vanishes there. Its low locus is then the residue
low locus, and it is smooth there by low genericity.

In $\mathrm U$ take the constant tuple $p$ at $g=0$.
By \cite[Theorem 7.6(ii), (7.3)]{OAI} there is a representative
$q$ of its residue with gap on the graph. On the residue low
locus of $p$ the image under $\Omega_q$ of the tangent space
equals the complex Lie algebra of the generic group on the base
residue low locus. The two loci lie in the enlargements of $N,L$
respectively by their fixed equations. On $N$ the differential
of $\Psi$ has locally constant rank near $p$ by algebraicity
of $\Omega$ and $k$-genericity. Along the local fiber $\Psi=1$
its image is consequently the same space $E$. The point $q$
belongs to the enlargement of this local fiber. Reading the
Lie inclusion and smoothness componentwise in shrinking ordinary
neighborhoods gives irreducible $k$-subvarieties $L_i\subset L$
with marked smooth points $x_i\to x$ and
$\operatorname{Lie}(M_{L_i})_{\mathbb C}\subset E$.
This step only uses internal inclusions after applying the gap
property.

Let $U$ be the joint rational Betti space. The rational part
$R=E\cap\operatorname{End}_{\mathbb Q}(U)$ is closed under
brackets. For $v\in R$ solve $\Omega(X)=v$ on $N$ over $k(N)$
by equality of ranks after embedding at $p$. The resulting
rational vector field is regular at $p$. Apply the Maurer--Cartan
identity to two such fields. Each connected $M_{L_i}$ normalizes
$R$ since its Lie algebra is contained in $R$. The connected
rational group $H$ generated by these groups has complex Lie
algebra contained in $E$. Indeed a finite product of maximal
closure dimension, allowing repetitions, has closure $H$ by
irreducibility and stability under multiplication by each factor.
Right-translated derivatives of its product map belong to
$R_{\mathbb C}$, so generic smoothness gives the inclusion.

Realize $H$ as the stabilizer of a rational line in a sum of
tensor powers by the polynomial construction of
\cite[Lemma 6.1]{OAI}. At very general points of the marked
branches of $L_i$ this line is a Hodge substructure, necessarily
of type $(j,j)$. Its least containing weight step $W_{2j}$ is
fixed by flatness. Twist the entire tensor system by $j$ and
take a nonzero integral vector $v$ on the line. The closed
analytic condition $v\in W_0\cap F^0$ holds on those branches.
Thus there are $k$-points tending to $x$ at which the same flat
determination of $v$ is Hodge, by \'{e}tale coordinates near $x_i$.
It is Hodge at $x$ as well.

On the smooth locus of $L$ consider the sheet through $(x,v)$
of the \'{e}tal\'e space of the lattice. By
\cite[Theorem 1 and Corollary 2]{BPS}, using a smooth projective
compactification and Chow's theorem, each component of the Hodge
locus has finite projection with closed algebraic image. If the
germ on this sheet were proper, its finitely many irreducible
branches through $(x,v)$ would lie on components of dimension
less than $\dim L$ by local equidimensionality of each irreducible
component. Their images would cover the above $k$-points sufficiently
near $x$. On an affine $k$-open of $L$ about $x$ choose a nonzero
complex regular function vanishing on these images. Expand it
in $k$-linearly independent complex coefficients times regular
functions over $k$. Each of the latter vanishes at those $k$-points
and hence at $x$, contradicting genericity. Thus $v$ is Hodge on
an open patch, so $M_L\subset H$. This proves \eqref{eq:arithrank}.

Let $Z$ be irreducible and relatively closed in a $k$-input $X$.
Choose $x$ very general on a marked smooth piece of $Z$, so
$L$ gives its $k$-closure in $X$ and $N$ contains the graph germ
along $Z$. Indeed one can avoid the zeros of all the countably
many tests over $k$ which do not vanish identically on the piece.
Write
\[
 F=c^{-1}F_{\mathrm{dR}},\qquad
 \pi(y,\sigma)=(y,\sigma^{-1}F_{\mathrm{dR}}(y)).
\]
The flags induced by cocharacters of $M_Z$ with the prescribed
indices and orbit dimension $d(Z)$ form a finite union of orbits
by \cite[Lemma 6.2]{OAI}. Its closure is defined over $k$ by
eliminating splitting bases, testing cocharacter membership by
Laurent coefficients and orbit dimension by Lie rank. It contains
$F(x)$, so $\dim\overline{\pi(N)}\le\dim L+d(Z)$. For
$(\xi,\eta)=d\pi_p(w)$ one has
\begin{equation}\label{eq:arithdiff}
 dF_x(\xi)-\eta=\Omega_p(w)\cdot F(x).
\end{equation}
On the image of $T_pN$ the left side has rank at least $d(L)$
by \eqref{eq:arithrank} and Lemma~\ref{lem:increment}, with
kernel dimension at least $\dim Z$ by the graph tangents. Hence
$d(L)+\dim Z\le\dim L+d(Z)$. This gives $e(L)\le e(Z)$ and
proves descent for optima.

\subsection{Computing the list}

We use the proof of \cite[Proposition 8.1]{OAI} with $d$ in
place of special dimension. Its identification of the two dimensions
for Shimura varieties is unnecessary here. The preceding descent
replaces the use of arithmetic special closures. We spell out how
the uniformity in $\mathrm R$ enters.

Fix a standard valid record and standard algebraic $X$. In the
countably saturated models of the fixed finite theory in
\cite[\S7.2]{OAI}, quantify over internal realizations satisfying
\S7.3 there and over optima defined over the internal algebraic
numbers, testing optimality against all internal complex enlargements.
No descent assertion in these models is required.
For such a $Z$, put $s=\dim Z$ and let $B_0$ be the maximum of
two, its degree, the absolute degree of its normalized Chow field
and the ceiling of its logarithmic Chow height. On an \'{e}tale
coordinate patch choose a smooth algebraic point $b$ of $Z$ with
degree and logarithmic height bounded by $B_0^{O(1)}$ as in
\cite[\S8.1]{OAI}. Mark at $b$ and let $H\ge2$ be the least
integer bounding the absolute entries of integral bases over
$\mathbb Q$ of the generic Hodge spaces in the detecting list
of \cite[Lemma 6.1]{OAI}. Suppose $u=\max(B_0,H)$ is infinite.
The basis entries have logarithmic heights at most $\log u$.

At sufficiently large standard $g$, the sampling argument of
\cite[Lemmas 8.2--8.3]{OAI} supplies a graph point $p$ on a
parametrized open piece of $Z$. Its base has gap and every low
base polynomial vanishing there vanishes on the piece. The point
and the $s$ graph derivatives are moderate with independent base
projections modulo negligible errors. Every low frame polynomial
negligible at $p$ has negligible derivatives on these vectors.
The hypotheses used for sampling are the algebraic patch bounds,
the marked sectors and the comparison bounds from
\cite[(6.1), Lemma 10.3]{OAI}. In particular all apply to the
fixed mixed presentation. The base avoidance uses projection of
the proper zero sets to the independent coordinates, a grid larger
in each direction than their total degree and the product formula
at a lift. The derivative test uses the resulting holomorphic
bounds and the count of polynomial tests.

Write $T,Y$ for the frame and base residue low loci, taking
relative closure in $X$ for the base. We have $Z\subset Y$ by
base avoidance. The orbit-closure equations used for $\pi$ above
are low, since $M_Z$ is cut out by the chosen bases and elimination
uses boundedly many variables. They vanish at $p$, hence at the
gap representative $q$ on the graph given by
\cite[Theorem 7.6(ii)]{OAI}, and therefore on $T$ after pullback.
Thus $\dim\overline{\pi(T)}\le\dim Y+d(Z)$. At $q$ impose the
tangent equations of $T$ and $\Omega_q(w)=0$. The sampled
derivatives solve these linear equations up to negligible errors
by the derivative test, horizontality and equality of residues.
Indeed one takes low local equations cutting out $T$ smoothly
at $q$ and clears the connection denominators, retaining inverses
in the chart. A maximal nonzero minor has moderate inverse by
gap. Correct the vectors by negligible amounts on its columns
to obtain exact solutions, still independent on the base. Now
\cite[Theorem 7.6(ii), (7.3)]{OAI} and \eqref{eq:arithdiff}
at $q$ give
\[
 d(Y)+s\ \le\ \operatorname{rank}(d\pi_q|_{T_qT})
   \ \le\ \dim\overline{\pi(T)}\ \le\ \dim Y+d(Z).
\]
Consequently $Y=Z$ by optimality, so low equations give
$B_0\le u^{o(1)}$ by \cite[Lemma 7.2]{OAI}.
Part (i) of the comparison theorem on this low $Z$ at the
original marking gives $H\le u^{o(1)}$ after clearing a standard
number of denominators, a contradiction.

Thus $B_0$ is standard for every witness in every such model.
The test $B_0\le n$ is increasing and has a fixed formula,
with the record, realization, input and optimum as variables.
The proof enumeration of \cite[Lemma 7.1]{OAI} computes a bound
on valid inputs. Here the theory is fixed as in that reference
for all inputs, including all finite powers. If the enumeration
found no bound, compactness and saturation would give one witness
violating all standard bounds. For actual inputs descent now
allows the finite enumeration of \cite[Lemma 4.1]{OAI} by
isolating roots of bounded integral polynomials for the normalized
Chow coordinates. Even spurious arrays can be used. Recover the
points where the form vanishes for every tuple of hyperplanes
through the point, intersect with $X$, take irreducible components
and remove duplicates. This recovers every optimum.

To compute $d(A)$ for each candidate $A$ use
\cite[Lemma 17.2 and \S\S17.2--17.3]{OAI}. These steps concern
the recorded triple alone. At a smooth algebraic point the
lemma computes a bound for rational generic Hodge bases and
a separation from zero for nonzero values of any given polynomial
over $k$ on the comparison matrix. For the latter test the
gap lift at $g=0$ fixes the algebraic base and therefore fixes
the frame on the continued graph. The recorded anchor vectors
and their spanning monodromy translates determine the anchor
comparison by transport. Integrating the recorded forms against
the cycles, passing through the subquotient maps and continuing
in the connection gives certified approximations in the required
marking, even outside the presentation open. Thus the separation
test decides vanishing.

For each bounded candidate vector in $W_0$ impose membership
of its comparison image in $F^0$ in the algebraic frame bundle.
In a smooth affine chart with \'{e}tale coordinates on $A$, close
the ideal of these equations under the horizontal coordinate
derivations. The first equality of successive ideals is decidable
and implies stability by the product rule. Noetherianity gives
termination. Testing the resulting generators at the marked frame
is equivalent by analyticity to the Hodge condition on the germ.
Hence the surviving vectors span the generic spaces. Compute
their common stabilizer and the rank of its Lie action on the
flag at that same point by the polynomial tests. The orbit
dimension there is $d(A)$, even at a point with extra tensors.

Discard a candidate when a strict candidate enlargement has no
larger defect. Any witness to failure of optimality enlarges to
an optimum by maximizing dimension subject to the same upper
bound on defect. Thus this finite test suffices. If a level map
was used, take images by elimination, remove duplicates and
repeat the inclusion test, preserving the defects by dominance
and finiteness. The lifting observation ensures completeness.
Chow equations for the outputs follow by eliminating the projective
point in the incidence with hyperplanes and taking the reduced
equation.

\subsection{A common section for complex inputs}\label{subsec:arithpower}

We use the fiber powers of \cite[Lemma 3.2]{OAI} with the
increment in Lemma~\ref{lem:increment}, as in \cite[\S8]{AG}.
Suppose $B\subset\mathbb P^n$ and the input has total degree
at most $D\ge1$. Put $h=\binom{n+D}{D}$, $t=h^2$ and take
the family $\mathcal X\subset\mathbb A^t\times B$ defined by
$h$ universal forms of degree $D$. This includes every relative
closure in question. Indeed a point off an irreducible projective
component is separated from it by a form of degree at most that
component's degree, by projection to a hypersurface
\cite[\S3.3]{OAI}. Multiply these forms across components, pad
to degree $D$ with a linear form nonzero at the point and take
a basis of the vanishing space, padded by zeros.

Let $R_i$ denote the $i$-fold fiber power over $R_0=\mathbb A^t$,
with reduced structure. Use the constant unit on $R_0$ and the
joint list from the $B$ factors on the ambient products. For
$m=t+1$ compute $\mathcal O(R_m)$ by the preceding algorithm.
The record on the smooth ambient product uses products of level
covers, compactifications and sector charts, pulling back each
generator, its marked data and its diagrams under projection.
The same arithmetic fields work for repeated copies. This is the
direct sum construction of \cite[Definition 6.7 and following
paragraph]{OAI}. No smoothness of $R_m$ is required.

For each $T\in\mathcal O(R_m)$ let $T_i$ be the relative
closure of its projection in $R_i$. Fix $b\in R_0(\mathbb C)$
and a nonempty finite list of optima of $X_b$. Choose one very
general point $x_{i,Z}$ for each slot and list member, so that
each prefix $(b,x_{1,Z_1},\ldots,x_{i,Z_i})$ realizes the joint
flag dimension of $P_i=\{b\}\times\prod_{j\le i}Z_j$.
Simultaneous choice works by dominance of coordinate projections
from the product of the choices, since repetitions use distinct slots.

Starting at $b_0=b$, try at step $i$ to choose a list member
$Z_i$ that is a component of none of the fibers $T_i(b_{i-1})$,
then append $x_{i,Z_i}$ to form $b_i$. If all steps succeed,
enlarge $P_m$ inside $R_m$ to an optimum $T$ of no larger
defect, again by maximizing dimension. A component $W_i$ of
$T_i(b_{i-1})$ containing $Z_i$ strictly contains it. Therefore
\[
 d(W_i)-d(Z_i)\ge 1+\dim W_i-\dim Z_i
 \ge 1+\dim T_i-\dim T_{i-1}-\dim Z_i
\]
by optimality and the fiber dimension inequality. With
$\Delta_i(T)=d(T_i)-d(T_{i-1})$ and likewise for $P$, we have
\[
 \Delta_i(T)-\Delta_i(P)
 \ge d(\{b_{i-1}\}\times W_i)-d(\{b_{i-1}\}\times Z_i)
 \ge d(W_i)-d(Z_i).
\]
Indeed first forget the last slot in Lemma~\ref{lem:increment},
using equality for the slice of $P_i$ by the choice of both
prefixes, then retain just the last slot on the two slices.
Summing gives $e(T)-e(P_m)\ge m-\dim T_0>0$, a contradiction.

Thus for one common prefix every listed optimum is a component
of some $T_i(b_{i-1})$. Projecting a projective closure to fewer
factors cannot increase its Segre degree by nonnegativity of
multidegrees. Fixing the prefix is a linear section on the
Segre variety, so the total degree of the components of each
fiber is at most $\deg T$, by successive hyperplane sections
and restriction to the open part. Consequently the computable
sum of degrees over $\mathcal O(R_m)$ bounds every finite
list. This proves finiteness and the claimed recursive bound,
completing the proof of Theorem~\ref{thm:pg}.

\section{Recovering the representations lost by the adjoint}\label{sec:lift}

We use the following two inputs of the pure-variation manuscript
\cite{AG}, with its comparison hypotheses as in its Section 1.
We detail their scope because the passage from an adjoint
representation to an arbitrary coefficient is essential here.
\begin{enumerate}
\item For an integral polarizable pure variation on a smooth
connected complex quasi-projective base, make the finite cover
and pointed spread in \cite[Sections 6--7, proof of Proposition 7.1]{AG}.
On this spread the rational local system of the Lie algebra of
connected monodromy has finite orbit under transport in the
parameter base. We use the assertion at the start of the
extension step of that proof, before the adjoint is extended.
The spread has a section and a smooth relative projective
compactification with relative normal crossings boundary.
\item For such a variation on the complexification of a smooth
connected quasi-projective variety over $k=\overline{\mathbb Q}$,
write $H$ for its connected algebraic monodromy and $J=H^{\rm ad}$.
By \cite[Propositions 4.1 and 5.1]{AG}, after finite \'etale cover
the Lie variation $\mathfrak h$ has a filtered regular singular
connection over $k$, including its bracket, and an arithmetic
dyadic realization with image in $J(\mathbb Q_2)$. The latter
extends over a good model away from finitely many primes with
punctual purity of weight zero for all embeddings.
\end{enumerate}
Here and below a rational variation with a full invariant lattice
qualifies as integral. The cited inputs invoke the comparison results
of \cite{ADC,MAP,OAI}. We do not assume a realization theorem for
general coefficient systems.

\begin{lemma}\label{lem:spread}
After finite \'etale cover, a polarizable pure integral variation
$V$ on $S$ is the restriction, as a rational variation, of a
polarizable pure variation with invariant lattice on the
complexification of a smooth connected quasi-projective variety
over $k$.
\end{lemma}
\begin{proof}
Work on the connected monodromy cover used in the first input.
Write $\rho:\pi_1(S)\to H(\mathbb Q)$ for the monodromy there,
reusing $S$ for the cover. The group $H$ is connected semisimple
by \cite[Theorem 1]{Andre}. For trivial $H$ the variation is
constant by the fixed part theorem and we can use a point, or
pull back that constant to a spread of $S$.
Otherwise, on a finite-index subgroup of the parameter group
the adjoint local system is preserved up to isomorphism.
The conjugating matrices normalize its Zariski closure
$H^{\rm ad}$ in the adjoint representation. As outer
automorphisms of this semisimple adjoint group form a finite group, there are only finitely many
induced outer actions. This assertion is independent of the
conjugating matrix, since two choices differ by a centralizer.
For the kernel of that action, conjugate over $\mathbb C$ by a
lift to $H$ of the inner automorphism. The transported $\rho$
then differs from the original by a homomorphism
$\pi_1(S)\to Z(H)(\mathbb C)$. There are finitely many such
homomorphisms by finite generation and finiteness of the center.
Complex equivalence of two rational local systems implies rational
equivalence here: the space of intertwiners is defined by rational
linear equations and invertibility is a nonempty open condition.
Thus the original rational local system has finite orbit.

Apply \cite[Theorem 1.1, $(1)\Rightarrow(3)$]{EK} to this
variation on the fiber. The spread is a good algebraic morphism
and the section supplies hypothesis III. The finite \'etale
base change descends to $k$ by \cite[Theorem 1.1]{Lan}. This
gives the required extended variation on the complex total
space. We can pass to further finite covers of that space,
restricting to a connected component above the original fiber.
\end{proof}

\begin{proposition}\label{prop:anchor}
On a dense open after finite \'etale cover, $V$ is a quotient
of the tensor product of a constant pure variation and the
pullback, by a complex algebraic map, of an anchor in the sense
of \cite[Definition 6.5]{OAI}.
\end{proposition}
\begin{proof}
Use Lemma~\ref{lem:spread}. We work with the extended variation,
again written $V$, on $X_{\mathbb C}$, with $X$ over $k$.
Pass to connected monodromy and apply the second input above
to this extended variation. In what follows $H$ is its own
monodromy closure, so its given action on a fiber $V_o$ is
faithful. The constant case uses the unit anchor. We can restrict
to an affine $k$-open meeting the original fiber, choosing it
from an affine cover. Connected finite \'etale covers and
restriction to dense opens preserve the connected closure.
Choose $o\in X(k)$ on the resulting affine base.

\medskip\noindent\textbf{The matched system.}
Inside $\operatorname{End}(V_o)$ let $D$ be the rational linear
span of the monodromy matrices. It is also the linear span of $H$
by density. On $X^2$ use the sub-local system $L$ of
$V\boxtimes V^\vee$ with fiber $D$ at $(o,o)$, with action
$(h_1,h_2)A=h_1 A h_2^{-1}$. This is a Hodge subvariation.
Indeed at the diagonal base point the Hodge homomorphism
normalizes $H$ by normality in the generic Mumford--Tate group
\cite[Theorem 1]{Andre}, so conjugation preserves $D$. The
orthogonal projector for the product polarization onto $D$ is
defined there and invariant under both monodromies. It is
of type $(0,0)$ there and hence everywhere by the theorem of
the fixed part. Thus $L$ is polarizable of weight zero and
inherits a full lattice. If $U_i$ run through the distinct
irreducible complex constituents of $V_o$, semisimplicity
and the double centralizer theorem give
\[
           D_{\mathbb C}=\bigoplus_i\operatorname{End}(U_i)
\]
acting by the identity on multiplicity factors. As modules for
$H\times H$ the summands are irreducible and pairwise distinct.
The identity matrix is cyclic even under the first monodromy
alone and is a Hodge vector at $(o,o)$.

\medskip\noindent\textbf{The arithmetic local system.}
The central isogeny $H\to J$ identifies sufficiently small
open subgroups $U\subset H(\mathbb Q_2)$ and
$U'\subset J(\mathbb Q_2)$ by the local inverse theorem.
First restrict the actual Betti monodromy to $U$ by a
connected finite cover, descending the cover to $k$. Its
dyadic closure still maps into $U'$ (take compact open
subgroups). After extending the number field of definition
we can suppose that the arithmetic image is in $U'$ as well:
the inverse image is open and contains the geometric group.
Extend the cover over a localized smooth model. The same
inclusion holds on that model by surjectivity from its generic
fiber on fundamental groups. The inverse on $U'$ gives an
arithmetic lift agreeing with the actual Betti representation
on the geometric group. Use this lift in both variables on
the square. The diagonal identity is fixed by arithmetic
conjugation at the rational base point, enlarging the field
for that point.

For a closed point the adjoint eigenvalues have absolute value
one under every embedding, with the usual residue field powers
when projecting to either factor. In a maximal torus containing
the semisimple part of the lift, every character has a positive
multiple in the root lattice since $H$ is semisimple. Its value
is therefore algebraic of absolute value one under every
embedding. This proves punctual purity for the matched system,
including for constituents with nontrivial central character.

\medskip\noindent\textbf{The connection.}
Use the descended bundle of Lie frames of $\mathfrak h$, taking
the connected choice of inner frames determined by a marking.
More explicitly the components of Lie isomorphisms modulo $J$
form a finite \'etale scheme over $X$. The marked choice gives
a section over $\mathbb C$ by inner monodromy and hence over $k$
by invariance of finite \'etale covers. Call the resulting
$J$-torsor $P$. It has the horizontal distribution from the
bracket connection. Over $\mathbb C$ it has a finite \'etale
cover by the torsor of $H$-frames for $V$. To see algebraicity,
present $H\subset\operatorname{GL}(V_o)$ as the stabilizer of
a tensor line by Chevalley's theorem. That line has a fixed
generator since $H$ is semisimple. Transport the generator
as a global horizontal tensor. It is algebraic by regular
singular comparison, and the frames preserving it give the
algebraic reduction to $H$. Differentiation into Lie frames
is algebraic by the same comparison for the inclusion of
$\mathfrak h$ in the endomorphism bundle. On fibers this is
the central isogeny, so the map is finite \'etale by local
triviality of the torsors.

Descend the finite cover to $k$ using \cite[Theorem 1.1]{Lan}
on $P$. The $H$-action descends too: it is an isomorphism
between the two finite covers pulled back over $P\times H$
by projection and by the action through $J$. Use full faithfulness
there and check the action law after base change.
Horizontality lifts uniquely through the \'etale map.
The associated bundle for $D$ on the product of the two
lifted torsors has, over $\mathbb C$, exactly the original
regular singular connection on $L$.

\medskip\noindent\textbf{The filtration.}
In compatible flat coordinates let $G$ be the generic
Mumford--Tate group of $V$. The Hodge cocharacters $\mu_x$
project to the same cocharacter of $G/H$. Indeed $G/H$ has a
faithful representation obtainable as a subquotient of tensor
constructions on $V_o$. The associated variation has trivial
monodromy and is constant by the fixed part theorem.
Here one may split the subquotient by reductivity and use the
corresponding invariant projector. Multiplication
$H\times Z_G(H)^\circ\to G$ is an isogeny onto $G$ with finite
kernel. After one common power $N$ we can therefore write
\[
                \mu_x(z^N)=\lambda_x(z)\,\nu(z)
\]
with $\lambda_x$ in $H$ and $\nu$ in the connected centralizer,
independent of $x$. Indeed the projection of the centralizer
to $G/H$ is an isogeny and a lifted cocharacter is unique.
The $\lambda_x$ are conjugate in $H$ since their images in
$J$ are conjugate. On $D$ the centralizer cancels, leaving
the action $A\mapsto\lambda_x(z)A\lambda_y(z)^{-1}$.
Its indices are multiples of $N$.

Choose a representative $\lambda$ of the common conjugacy
class in a split maximal torus over $k$. Rescaling the adjoint jumps by $N$ preserves the flag. The
filtration of the adjoint Lie algebra specifies the reduction of $P$ to
the parabolic of the projected cocharacter: its stabilizer
is the parabolic, as is seen from the root decomposition.
The reduction is algebraic over $k$ because the filtration
and the orbit map are defined there and the orbit is the
projective flag variety. Pull it to the lifted torsor, where
the group is the parabolic $P_\lambda$ of $H$. On $D$ take
the filtration for $(\lambda,\lambda)$ dividing all indices
by $N$. It is defined over $k$ and preserved by
$P_\lambda\times P_\lambda$, by the cocharacter limit
criterion in the representation on $D$. The two reductions
thus define the filtration over $k$, and the calculation
with $\mu_x,\mu_y$ identifies it with the original one.
At the diagonal the identity is independent of the common
frame, giving the required $k$-rational de Rham vector.

This proves every anchor condition. Finally the map
$X_{\mathbb C}\to X_{\mathbb C}^2$, $x\mapsto(x,o)$, pulls
$L$ back to a system whose evaluation on the constant $V_o$
surjects onto $V$ as a variation, since the span contains
the identity in flat coordinates. Restrict to the original
fiber and its cover.
\end{proof}

\section{Arbitrary extension classes}\label{sec:extensions}
We work rationally. Throughout this section a generator on a
smooth complex base $S$ means
\[
                R^j f_* L(i), \qquad j=\dim(Y/S),
\]
where $f:Y\to S$ is smooth affine, $L$ is pulled back by an
algebraic map to an anchor over $k$, and a good relative
compactification is available. The families and maps to the
anchors can have arbitrary complex coefficients. All constructions
in this section may first be made on a dense open. We keep
track of the need to pass to a cover separately.

\begin{lemma}\label{lem:gens}
Every finite list of generators on a smooth connected affine
complex base, after shrinking, comes by pullback from a joint
list of path-geometric triples over $k$. One can take the
map of the shrunken base to be a locally closed immersion.
Tensor products of generators are generators.
\end{lemma}
\begin{proof}
Spread out the finite algebraic data of the base, families,
maps to the fixed anchor bases and compactifications with
boundary strata over a smooth integral parameter variety over
$k$. The original parameter is generic over $k$. Shrinking
over $k$ and then taking a dense open of the original base
gives the required smooth total base and families with good
compactifications. Indeed all nonempty opens of the integral
spread defined over $k$ meet the geometric generic fiber
densely when it is integral, as we may arrange by geometric
integrality of the original base. Affineness can be preserved
by spreading equations in relative affine space. The inclusion
of the fiber gives the immersion. The ordinary cohomology
triples and base change are supplied by
\cite[Proposition 10.1]{OAI}. Their degrees and coefficients
are those of Definition 6.7 there. For tensor products use
fiber products over $S$ and the external product of the
anchors on their product base. K\"unneth and affine vanishing
with local coefficients leave only the top degrees in the
sum of the two relative dimensions. The anchor conditions are
preserved as in \cite[after Definition 6.7]{OAI}.
\end{proof}

\begin{proposition}\label{prop:realize}
For any admissible graded-polarizable integral variation $V$
on $S$, there is a connected finite \'etale cover of a dense
open on which $V$ is a subquotient of a finite sum of
generators tensored with arbitrary constant mixed Hodge
structures.
\end{proposition}
\begin{proof}
We may use rational variations admitting a lattice throughout.
For pure variations use Proposition~\ref{prop:anchor} with
relative dimension zero. For a point the assertion holds with
the unit generator. In the induction write
\[
           0\longrightarrow A\longrightarrow V
             \longrightarrow B\longrightarrow 0
\]
with $B$ the top weight graded piece. Apply the induction
hypothesis to $A$ and the pure result to $B$ and $B^\vee$.
Take a common connected covering and affine open, shrinking
the original base to make all intermediate covers finite
\'etale and preserve the constructions. This is possible
since the image of a proper closed subset under a finite
dominant map of irreducible varieties of equal dimension is
proper. The class of subquotients has the required tensor
closure by Lemma~\ref{lem:gens}. Put $D=B^\vee\otimes A$ and
take $E$ to be the pullback of $B^\vee\otimes V$ along the
identity section of $\operatorname{End}(B)$. Thus
\[
              0\longrightarrow D\longrightarrow E
                \longrightarrow\mathbb Q(0)\longrightarrow0.
\]
Evaluation $E\otimes B\to V$ is surjective, as seen on $A$
and on the quotient. It suffices to treat $E$.

\medskip\noindent\textbf{Two marked points.}
Keep the preceding affine base $S$ fixed for coefficients.
Choose $a\in S(\mathbb C)$. Over a dense open $U$ of $S$
there is a smooth family of connected affine curves $C_x$
in $S$ with disjoint sections $a,x$. In dimension one take
the fixed curve. Otherwise take successive general hypersurfaces
of sufficiently high degree through the two points over the
function field of the moving point. The systems separate
tangent directions at the two base points and are embeddings
off them in the sense that the induced maps there are locally
closed immersions. Bertini gives smoothness there and geometric
irreducibility at each cut down to dimension one, and the two
prescribed points are smooth by the tangent condition.
The generic choices exist over the infinite function field.
Spread out and shrink. These curves are closed in the affine
base and the total family is affine over $U$.

For each coefficient variation $M$ used below put
\[
           F(M)_x=H^1(C_x,\{a,x\},M).
\]
This is exact on the finite diagrams under consideration.
Indeed relative degree zero vanishes by evaluation at $a$
and degrees above one vanish by affineness and the sequence
of the pair. We use the natural mixed Hodge structures and
maps on these groups. More explicitly, extend by zero from the
complement of the two sections, then take ordinary direct image
to $U$. The localization triangle computes the shifted cone of
restriction to the two sections in mixed Hodge modules
\cite[Theorem 3.27, following remark and Section 4]{Saito}.
Shrink once so the finitely many cohomology objects are
smooth and base change holds. These assertions can be
checked on constructible complexes by generic base change
and stratification. The exact sequences on fibers are then
sequences of variations. In particular $F$ commutes with
tensoring by a constant by the projection formula.

The boundary map to $F(E)$ takes
$T_x=E_a\times_{\mathbb Q(0)}E_x$ into $F(D)$, since the two
scalar values agree. Together with projection to the first
factor it gives an injection
\[
                    T\hookrightarrow E_a\oplus F(D).
\]
Indeed a pair in the kernel comes from a flat section on
$C_x$ zero at $a$, so is zero. Also $T\to E$ is surjective.
The constant factor $E_a$ here is unrestricted. In the notation
of the proposition it is the tensor product of the unit generator
with a constant. By exactness
it remains to handle $F(M)$ for one generator $M$.

\medskip\noindent\textbf{Keeping the degree equal to the relative dimension.}
Write $M=R^j f_*L$, suppressing a Tate twist. Put
$Z_x=Y\times_S C_x$ and let $D_x'$ be the inverse image of
the two sections. The relative Leray sequence gives
\[
   F(M)_x \simeq H^{j+1}(Z_x,D_x',L).
\]
Indeed every row has only the first relative column by the
same vanishing, using the good compactification for local
constancy and base change. Equivalently apply relative
cohomology on the curve to the truncation filtration of
the direct image, where each cohomology local system
contributes in relative degree one. This also proves
compatibility with the variations using the preceding
mixed Hodge module construction.

The $Z_x$ are smooth affine of dimension $j+1$, with smooth
divisor $D_x'$. With $s$ its defining section in
$\mathcal O(D_x')$ form the variety affine over $Z_x$
given by
\[
          W_x=\{(u,v):uv=s,\ u\in\mathbb A^1,\
                                    v\in\mathcal O(D_x')\}.
\]
It is smooth of dimension $j+2$ since $s$ cuts out a smooth
divisor. In families this gives smoothness over $U$. Use the idempotent resetting $(u,v)$
to $(1,s)$, and denote the kernel of its pullback by a
subscript $0$. Then
\[
           H^{j+2}(W_x,L)_0
               \simeq H^{j+1}(Z_x,D_x',L)(-1).
\]
Here $L$ is always pulled back. To verify this adaptation of
\cite[(6.3)]{OAI}, take the relative group of $W_x$ modulo
the inverse image of $D_x'$. Map it to absolute cohomology
and restrict it to the relative pair on $u\ne0$. Both maps
are isomorphisms on the kernel. This can be checked on
direct images over $Z_x$. Off the divisor the comparisons
are identities. In a coordinate polydisk at the divisor
the coefficient is constant and $uv=z_1$. Scaling $u,v$
to zero and changing $z_1$ accordingly retracts the pair
to its common central subset. The relative stalk vanishes
and the reset is the identity on absolute stalk cohomology.
On $u\ne0$ the pair is a product with $\mathbb G_m$, with
zero relative stalk at the divisor. K\"unneth there selects
the $H^1(\mathbb G_m)$ factor in the kernel. All arrows are
induced by maps of pairs or exterior products. They give
the stated isomorphism in variations after shrinking.
A good compactification for $W$ exists after shrinking by
resolution in characteristic zero. Thus a twisted generator
of relative dimension $j+2$ supplies the required subobject.
This completes the induction.
\end{proof}

\section{Finiteness with arbitrary constants}
\begin{lemma}\label{lem:constant}
Suppose that for the joint variation of $V$ on every power
of $S$ there are finitely many $e$-optima on each locally
closed input. The same holds after adjoining an arbitrary
constant mixed Hodge structure $C$.
\end{lemma}
\begin{proof}
On a power we may include $C$ just once. Thus it suffices
to prove the one-base assertion with $S$ allowed to be any
such power. Fix the input $X$. Set $m=d(C)+1$ and consider
the finite list of optima on $X^m$ for $V$ alone.
Repeat the common-section argument in
Section~\ref{subsec:arithpower} with $R_i=X^i$ and a point
at the root. Start with any finite list of optima for $V+C$
on $X$ and take the very general samples for the joint list
\emph{including} $C$. If there is no common section, each
successive $Z_i$ is strictly contained in a fiber component
$W_i$ as there. Enlarge $P=\prod_i Z_i$ to an optimum $T$
for $V$ alone with $e_V(T)\le e_V(P)$. Include $C$ at the
root and in all the prefix and last-slot projections. By
Lemma~\ref{lem:increment} the excess of the $i$th increment
for $T$ over that for $P$ is at least
\[
 d_{V+C}(W_i)-d_{V+C}(Z_i)
       \ge 1+\dim T_i-\dim T_{i-1}-\dim Z_i.
\]
Consequently $e_{V+C}(T)-e_{V+C}(P)\ge m$. But adjoining
$C$ increases each orbit dimension by between zero and
$d(C)$, by projection and the product bound. This is a
contradiction. A common section bounds the length of every
finite list by the same sum of Segre degrees, proving finiteness.
\end{proof}

\begin{theorem}\label{thm:all}
For every admissible graded-polarizable integral variation
on a smooth complex quasi-projective variety, the $e$-optima
of every locally closed input form a finite set. For the
fixed embedded variation their total degree is bounded in
terms of the degree of the input.
\end{theorem}
\begin{proof}
Work first on the open cover of Proposition~\ref{prop:realize}.
For the direct sum of the generators, finiteness on all powers
follows from Lemma~\ref{lem:gens} and Theorem~\ref{thm:pg},
using the immersion also on powers. Apply Lemma~\ref{lem:constant}
and then the subquotient assertion of Lemma~\ref{lem:increment}.
Downstairs every optimal variety lifts to an optimal component
over it, since a strict enlargement on the finite cover has
strictly larger dimensional closed image and preserves generic
data under projection. Optima meeting a dense open restrict
to optima there and are recovered by relative closure. On
the complement repeat on a stratification by smooth locally
closed subsets, using Noetherian induction. Indeed an optimum
whose generic point lies in a stratum is optimal on intersection
with that stratum, by taking relative closures of any proposed
enlargements. This proves finiteness for any such variation.
Now apply Section~\ref{subsec:arithpower} once more using only
finiteness on the single incidence input over the parameter
space. This gives the degree bound without a computability
claim for abstract variations.
\end{proof}

\section{From optima to the atypical locus}\label{sec:period}
We specify the period quotient in the definition of atypicality.
Use the arithmetic quotient for the generic datum, at a level
where the period map is defined. One may work on a finite
\'etale cover to do this. Indeed at level four the algebraic
monodromy closure is connected and contained in the generic
group \cite[Lemma 6.3]{OAI}. Strict special subvarieties upstairs
and downstairs correspond by taking irreducible components of
inverse images and their images. To check this, dimensions and
generic groups are invariant under dominant generically finite
pullback, in compatible markings. Under a finite \'etale map
components above irreducible subvarieties dominate them by
flatness. An enlargement downstairs lifts to one containing
the chosen component, and strict enlargements upstairs have
strictly larger dimensional images. Thus maximality for the
generic group is preserved. The numerical test is unchanged.
For singularities use the specified quotient, or take the
images from the chosen cover if defining that test upstairs.
We make no invariance assertion for singularities under
a change of quotient.

By \cite[Theorem 1.1]{BBT}, in the form \cite[Theorem 3.29]{Khe},
the period map factors through
a dominant algebraic morphism $p:S\to T$ followed by a
closed analytic immersion. We use the reduced image closure,
so that $r(Z)=\dim\overline{p(Z)}$. We first prove the result
allowing any prescribed proper closed subset of $S$ in the
singularity clause. The following arguments adapt the
defect comparison in \cite[Section 4]{Goel26} and
\cite[Sections 2--3]{Gray}. We give them since the distinction
between the two defects also governs density.

\begin{lemma}\label{lem:period}
Every optimum for $\delta=d-r$ on a locally closed input is
an optimum for $e=d-\dim$ there.
\end{lemma}
\begin{proof}
Let $Z$ be such a $\delta$-optimum and let $U$ be a strict
irreducible relatively closed enlargement. Put
$C=\overline{p(Z)}$. Every component $W$ of
$U\cap p^{-1}(C)$ containing $Z$ dominates $C$, so
$r(W)=r(Z)$. A very general point of $W$ over the dense open
of $C$ attained by $Z$ has the very same period in the
quotient as some point of $Z$. Their structures are rationally
isomorphic. By specialization on $Z$ we get $d(W)\le d(Z)$,
with reverse inequality by inclusion. Hence $W=Z$ by
optimality. Near a general point of $Z$ the fiber of $p|_U$
therefore has the same reduced germ as the fiber of $p|_Z$. The fiber
dimension inequality gives
$\dim Z-r(Z)\ge\dim U-r(U)$. Subtracting these dimensions from
the two strictly ordered period defects gives the result.
\end{proof}

\begin{lemma}\label{lem:local}
At a very general smooth point $z$ of a strict special
subvariety $Z$, write $F$ for the local period lift.
The inverse image of $M_Z(\mathbb C)F(z)$ has reduced germ
$(Z,z)$. For every irreducible enlargement $U$ in $S$,
\[
                   \dim U-\dim Z\le d(U)-d(Z).
\]
\end{lemma}
\begin{proof}
Include a Tate line. Choose rational Hodge vectors detecting
$M_Z$ by \cite[Lemma 6.1]{OAI} and clear their denominators.
A finite tuple can be treated as one vector in a sum. Its
local Hodge locus contains $Z$ near $z$. We may choose $z$ so
that for every such tensor construction every component of the
space of integral Hodge classes through a lift of $z$ has image
containing $Z$. Indeed by \cite[Theorem 1 and Corollary 2]{BPS}
these component images are closed algebraic and there are only
countably many. The stabilizer of the tuple has constant dimension
under continuation on the component. The generic group of its
image has dimension at most $\dim M_Z$, by taking a Hodge-generic
point of the image and lifting. In compatible markings it contains
$M_Z$, so equality follows by connectedness. Specialness forces
the image to equal $Z$. Locally at the given lift all irreducible
germs of the tensor locus are accounted for in this way.

Every flag on the smaller orbit satisfies the detecting conditions,
since $M_Z$ fixes the tuple. Conversely the flags of $Z$ near $z$
belong to this orbit by conjugacy of the Deligne cocharacters on
a marked branch \cite[Lemma 6.2]{OAI}. This proves the germ
assertion. Use a local irreducible branch of $U$ through this
germ, carrying its generic tensors in the same marking. These
tensors remain Hodge along the branch by analytic continuation
from the smooth locus. The flags thus lie in the orbit
$M_U(\mathbb C)F(z)$, again by local constancy of the conjugacy
class. The smaller orbit inside it is smooth locally closed of
codimension $d(U)-d(Z)$. Pulling back that many local equations
and applying the analytic dimension theorem on the branch of
dimension $\dim U$ gives the inequality.
\end{proof}

\begin{theorem}\label{thm:finite}
There are finitely many maximal strict special subvarieties
satisfying $\delta(Z)<\delta(S)$. One can also include all strict
special subvarieties contained in any fixed proper closed
algebraic subset. In particular the atypical locus is a finite
union of proper special subvarieties.
\end{theorem}
\begin{proof}
Enlarge any numerically atypical $Z$ maximally subject to
$\delta\le\delta(Z)$. The enlargement is proper and
$\delta$-optimal. It is special, since keeping the generic group
in an enlargement cannot increase $\delta$. Use
Lemma~\ref{lem:period} and Theorem~\ref{thm:all}.

For a maximal strict special $Z$ contained in the prescribed
closed subset, every strict irreducible enlargement $Y$ there
fails to be special. It therefore lies strictly inside some
irreducible $U$ with $d(U)=d(Y)$. Lemma~\ref{lem:local} gives
$e(Z)\le e(U)<e(Y)$. Thus $Z$ is optimal in that closed
subset. Apply Theorem~\ref{thm:all} again. For the singularity
clause take $p^{-1}(\operatorname{Sing}T)$. If one tests instead
where the constructible image fails to be a smooth locally
closed analytic germ, use the inverse image of
$\operatorname{Sing}T\cup\overline{T\setminus p(S)}$.
Indeed the constructible image contains a dense open of $T$,
so its analytic closure locally is all of $T$. A locally closed
smooth image germ must therefore be the entire smooth germ
there. Algebraic and analytic closures agree for constructible
sets. Both choices give proper algebraic subsets.
\end{proof}

\section{Typicality and exceptional fibers}\label{sec:blowup}

We distinguish a component of an inverse image from a component
of an intersection in the period image. This distinction affects
the density question even for families of abelian varieties.
Here typicality uses the displayed dimension test and the
singularity clause of \cite[Definition 4.16]{Khe} and
\cite[Definition 2.2]{BKU}, applied to a strict special
subvariety of the base. In particular the numerical comparison
uses the dimension of its own period image.

\begin{theorem}\label{thm:blowup}
There is a smooth connected projective complex surface with a
polarized integral variation of weight one coming from an abelian
scheme, with proper period map and smooth period image, whose
typical Hodge locus is nonempty but whose full Hodge locus is
a union of two curves.
\end{theorem}

\begin{proof}
Use connected Siegel modular varieties $\mathcal A_g$ at a fixed
sufficiently deep neat principal level, with their universal
abelian schemes. The very general weight-one group is
$\operatorname{GSp}_{2g}$. Indeed a rational tensor Hodge
throughout the Siegel domain is fixed by all the Hodge
homomorphisms there. They generate the similitude group as
an algebraic group by simplicity of the adjoint group and the
weight homotheties. Apply countability in a marking.

We need the fact that for $g\ge3$ the exceptional set where this
group drops is a countable union of algebraic subsets of
codimension at least two. Algebraicity and countability follow
from the Hodge locus theorem \cite{BPS} applied to extra tensors.
For the codimension, on a marked branch of such a locus the flags
lie in the orbit of its generic group. In the usual coordinates
at a Siegel point the negative tangent space $W$ of this orbit
is a subspace of the symmetric $g$-by-$g$ complex matrices.
Indeed the symplectic Lie algebra splits into diagonal blocks of
degree zero and symmetric off-diagonal blocks of degrees $\pm1$
in dual unitary bases. Since the subalgebra is defined over the
reals and stable under the Hodge decomposition, it also contains
the conjugate block. Bracketing twice gives
\[
 X\overline{Y}Z+Z\overline{Y}X\in W
 \qquad(X,Y,Z\in W).
\]
If $W$ were full the opposite blocks and their brackets would
give the entire symplectic Lie algebra, and the weight would give
the full group. If $W$ were a hyperplane, diagonalize the complex
symmetric matrix of its defining linear form by unitary
congruence. Such diagonalization follows by maximizing the
absolute value of the quadratic form on the unit sphere, where
first variation in a perpendicular direction and its imaginary
multiple kills both cross terms, then inducting on the orthogonal
complement. Thus $W$ contains every off-diagonal symmetric matrix
unit $S_{ij}=E_{ij}+E_{ji}$. For distinct $i,j,k$ the displayed
operation on $S_{ij},S_{jk},S_{ki}$ gives $2E_{ii}$, a
contradiction. This proves the codimension assertion since the
ambient period map is locally an isomorphism.

Take $x\in\mathcal A_3$ representing the product of a very
general elliptic curve and a very general principally polarized
abelian surface, chosen jointly. Its group is
$\operatorname{GSp}_2\times_{\mathbb G_m}\operatorname{GSp}_4$
with common multiplier. In fact it preserves the splitting, and
projects onto both groups. The derived factors have nonisomorphic
simple Lie algebras, so the derived group is the full product
by the subdirect product lemma. The scalar homotheties give the
remaining dimension.

Choose smooth connected projective curves
$C\subset\mathcal A_3$ through $x$ and $D\subset\mathcal A_4$
such that every point of $C\setminus\{x\}$ and of $D$ has full
group in its respective factor. To see this, use the normalization
of the Satake compactification in the finite level cover.
The boundary has codimension $g$ by finiteness and the Satake
stratification \cite[\S\S1, 4, (4)]{GHSiegel}. In projective
embeddings cut by $\dim\mathcal A_g-1$ very general hyperplanes,
requiring all to pass through $x$ in the first case. For each
exceptional subset away from the required point, incidence at
a varying point imposes one independent condition per hyperplane,
more than the dimension of the subset. Its image in the parameter
space has proper closure. The same argument avoids the boundary.
Countably many such exclusions are possible over $\mathbb C$.
Bertini gives smoothness off the base point, and the differentials
can be chosen independent at $x$. Take a connected component,
the one through $x$ in the first case.

On $T=C\times D$ take the direct sum of the two universal
$H^1$ variations. The derived group at every point is the
product of the indicated derived groups, again because their
simple Lie algebras are pairwise nonisomorphic. Indeed a subalgebra
surjecting onto each simple factor is the full sum in this case,
by induction since any simple common quotient would require an
isomorphic factor. The multiplier is common. Thus the only
drop is on $W=\{x\}\times D$, and there are no further drops
there. The joint period quotient can be taken to be the product
of the two Siegel varieties, with period map the inclusion.
The generic flag dimension is $6+10=16$ and along $W$ it is
$1+3+10=14$.

Fix $y\in D$ and take $S=\operatorname{Bl}_{(x,y)}T$ with
the pulled-back abelian scheme and variation. The period map
is the blowdown followed by the inclusion. The entire Hodge
locus is the union of the strict transform $W'$ and the exceptional
curve $E$. Each is special. Its only strict irreducible enlargement
is $S$, with larger generic group. No point of either curve is
itself special, since the point group is the same as that of
the curve in compatible markings. We obtain
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Subvariety & $\dim$ & $d$ & $r$ & $\delta = d-r$ & $e = d-\dim$ \\
\midrule
$S$  & $2$ & $16$ & $2$ & $14$ & $14$ \\
$W'$ & $1$ & $14$ & $1$ & $13$ & $13$ \\
$E$  & $1$ & $14$ & $0$ & $14$ & $13$ \\
\bottomrule
\end{tabular}
\end{center}
The period image $T$ is smooth. Therefore $E$ is typical and
$W'$ atypical. The typical locus is $E$, proving the assertion.
\end{proof}

The example applies to the literal formulations of
\cite[Conjecture 2.7 and Theorem 3.9]{BKU},
\cite[Conjecture 4.17(b) and Theorem 1.4]{Khe} and
\cite[Theorem B(4)]{Gray}. It has a smooth closed period image,
so no choice of boundary convention is involved. The restriction
hypothesis in \cite[Definition 1.1]{Gray} holds by pullback of
the universal families at level over $k$ (use the geometric
presentation in Section~\ref{sec:cycles}). The dimension equality
at the start of \cite[\S10.1]{BKU} concerns an intersection
component in the image. The assertion immediately before
\cite[Definition 4.16]{Khe} passes from a component of the
inverse image in Proposition 4.11 there to such an image
component. Here $E$ is a component of the inverse image of the
product-type Hodge locus, while its image is a point on the
curve $W$ in that intersection.

\subsection{A density criterion on the base}

\begin{theorem}\label{thm:typical}
For the admissible mixed variations on a smooth irreducible $S$
considered here, the following are equivalent.
\begin{enumerate}
\item The full Hodge locus is Zariski dense.
\item The typical Hodge locus is Zariski dense.
\item Some strict special $Z$ satisfies
\[
       \dim S-\dim Z=d(S)-d(Z),\quad\text{or equivalently}\quad
       e(Z)=e(S).
\]
\end{enumerate}
In the pure case both density conclusions can be taken in the
usual complex topology. The equality in (3) alone implies density
of the full Hodge locus without arithmetic comparison.
\end{theorem}

\begin{proof}
By the finiteness of the maximal atypical special subvarieties,
(1) implies (2), and the converse is immediate. For a strict
special $Z$ we have $e(Z)\le e(S)$ by the local codimension
inequality for special subvarieties. If all these inequalities
are strict, enlarge each $Z$ maximally subject to defect at most
$e(Z)$. The resulting proper optima form a finite list by
Theorem~\ref{thm:all}. They contain the whole Hodge locus, proving
necessity.

Here is the local argument for sufficiency. Write $G=M_S$,
$H=M_Z$, in a common marking with Tate included, and let
$F$ denote the lifted period map. At a very general smooth
$z\in Z$ the inverse image of the local orbit
$\check D_H=H(\mathbb C)F(z)$ has germ $(Z,z)$ by the same
local detecting equations as in the codimension inequality.
Inside $\check D_G=G(\mathbb C)F(z)$ this smooth orbit has
codimension $c=d(S)-d(Z)$. Let $A$ be any proper closed algebraic
subset of $S$. Take a smooth local slice $L$ of dimension $c$
through $z$ transverse to $Z$ and not contained in $A$. Such
a general linear slice in local coordinates works by (3),
avoiding containment in the tangent cone of $A$ when $z\in A$.

In $L\times G(\mathbb C)$ near $(z,1)$ consider
\[
                I=\{(s,g):g^{-1}F(s)\in\check D_H\}.
\]
This is smooth of dimension $\dim G$, since the action in $g$
is submersive onto $\check D_G$. Its projection to the group
has isolated fiber germ at $(z,1)$. By the local finite mapping
theorem it is finite and onto after shrinking representatives
of the germs. The projection $I\to L$ is a submersion, so the
part over $A\cap L$ has smaller dimension. Its image in the
group is a proper analytic germ by finiteness.

Rational elements are dense near the identity in $G(\mathbb R)$. Its
subgroup of rational elements therefore has closure containing
$G(\mathbb R)^\circ$, since this closure is an open subgroup.
Indeed the unipotent radical has rational exponential coordinates.
In a rational Levi subgroup, regular semisimple rational Lie
elements span the Lie algebra by Zariski openness and lie in
Lie algebras of rational maximal tori. For each such torus the
norm from restriction of scalars over a splitting field has
surjective differential at the identity and rational points
dense near the identity in its source, an open of affine space.
Multiply finitely many of these maps and the unipotent coordinates
to obtain a submersion. The real group is a real form, so no
proper complex analytic germ contains its neighborhood. We can
therefore choose a rational $g$ avoiding the bad image. For any
solution in these representatives the point $s$ lies outside
$A$ and its group lies in $gHg^{-1}$. Indeed the rational
detecting vectors for $H$, translated by $g$, still belong to
$W_0\cap F^0$ there since $G$ preserves the weight filtration.
As $H$ is proper, $s$ belongs to the Hodge locus. This proves
(1).

In the pure case choose a real $g$ also outside the branch
values of the finite projection, a proper analytic subset in
characteristic zero. Thus the projection is submersive at a
solution. On the connected universal cover $\widetilde S$
consider the real analytic incidence
\[
 \{(s,g)\in\widetilde S\times G(\mathbb R)^\circ:
                      g^{-1}F(s)\in D_H\},
\]
where $D_H$ is the connected pure period domain through $F(z)$.
Locally at the chosen solution this is the restriction to real
$g$ of the complex incidence with the slice removed, since $D_H$
is open in $\check D_H$. Hence its group projection is a
submersion there. The incidence is smooth and projects
submersively to $\widetilde S$ by transitivity of
$G(\mathbb R)^\circ$ on $D_G$. The component through the
solution projects onto all of $\widetilde S$. Indeed, along
any path one can lift the path of flags under the real orbit
map starting at the given $g$, keeping $g^{-1}F(s)$ constant.
On this component the group projection is submersive on a dense
open set by real analyticity. Over every nonempty open in
$\widetilde S$ it thus hits a rational group element. This proves
analytic density downstairs, and removing the proper closed
atypical union retains density.
\end{proof}

\begin{corollary}\label{cor:typical-repair}
A typical special subvariety implies the density conclusions of
Theorem~\ref{thm:typical} if the period map is equidimensional
over its image. It also suffices that at a smooth point of the
period image the special image germ be a component of the
intersection with its Hodge subdomain, of the expected dimension.
\end{corollary}
\begin{proof}
In the first case the fibers on $Z$ have dimension at most
$\dim S-r(S)$. Typicality gives $r(S)-r(Z)\ge d(S)-d(Z)$.
Thus $\dim S-\dim Z\ge d(S)-d(Z)$ and the opposite inequality
always holds for special $Z$.

For the second assertion work locally at a general smooth point
of the specified intersection component, in a lifted chart of
the period image at neat level. Apply the same slice argument
there, using its inclusion into $\check D_G$ in place of $F$.
The slice has dimension $c$ because the intersection has codimension
$c$ in the image. To meet any prescribed nonempty Zariski open
of $S$, use the dominant algebraic factorization of the period
map \cite[Theorem 3.29]{Khe}. The image of that open contains
a dense algebraic open of the period image closure. Take its
complement as the bad set in the slice argument. A resulting
flag has a preimage in the prescribed open, and every preimage
has smaller group, since changes of marking in the quotient are
rational. This proves (1) and hence all the conclusions.
\end{proof}

\section{Isogenies and Griffiths groups}\label{sec:cycles}
We write $\operatorname{Griff}^c(X)_{\mathbb Q}$ for the group of
homologically trivial codimension-$c$ cycles on a smooth projective variety
modulo algebraic equivalence, with rational coefficients. For an elliptic
curve $E$ with origin $o$ we use the projector
\[
 \pi_1=\Delta_E-\{o\}\times E-E\times\{o\},\qquad
 \Pi_E=\frac{1}{5!}\sum_{\sigma\in S_5}\operatorname{sgn}(\sigma)
                  \,\sigma_*\circ\pi_1^{\otimes 5}.
\]
It is idempotent since $\pi_1$ is and its external fifth power commutes
with permutations. The sign compensates for the odd cohomological degrees.
Its realization on $H^5(E^5)$ is the projector onto
$\operatorname{Sym}^5 H^1(E)$.

\begin{theorem}\label{thm:cycles}
The following assertions hold.
\begin{enumerate}
\item For $g\ge3$ and $m\ge1$ there is a proper closed subset
$B_{g,m}\subset\mathcal M_g^m$ over $\mathbb C$ with this property.
Given a tuple $(C_i)$ outside $B_{g,m}$ and any isogenies
$f_i:J(C_i)\to A$ to a common abelian variety, the classes
\[
             (f_i)_*\big([C_i]-[-1]_*[C_i]\big)
 \quad (1\le i\le m)
\]
are linearly independent in $\operatorname{Griff}^{g-1}(A)_{\mathbb Q}$.
Here each curve is embedded by any choice of base point.
The isogenies need not respect the polarizations.
\item For every abelian threefold $A$ over an algebraically closed field
of characteristic zero, $\operatorname{Griff}^2(A)_{\mathbb Q}$
has infinite dimension.
\item Over any such field, for every elliptic curve $E$,
$\Pi_E\operatorname{Griff}^3(E^5)_{\mathbb Q}$ has infinite dimension.
\end{enumerate}
\end{theorem}

For $m=1$ the first assertion implies non-density in the question of
Laga and Shnidman \cite[\S1.5]{LagaSh}, even modulo algebraic equivalence.
Kerr and Tayou \cite[Corollary~4.1]{KerrTayou} obtained countability
of the torsion points of the Ceresa normal function on a dense open.
The second assertion extends Nori's very general theorem to every
abelian threefold, including those over $\overline{\mathbb Q}$.
For earlier examples over $\overline{\mathbb Q}$ see
\cite[Theorem~C and preceding discussion]{ShSw}.
For the third assertion we use the family and a Betti nonvanishing
theorem of Rudd \cite{RuddD,RuddE}. His Theorem~1.1 in \cite{RuddE}
gives infinite rank for all but finitely many rational $j$-invariants.
Our conclusion includes all CM curves.

\subsection{Detection by extensions}
For a polarizable rational Hodge structure $V$ of weight $-1$ set
\[
 J_{\mathbb Q}(V)=\operatorname{Ext}^1_{\mathrm{MHS}_{\mathbb Q}}
       (\mathbb Q(0),V)=V_{\mathbb C}/(F^0V_{\mathbb C}+V_{\mathbb Q}).
\]
Let $L(V)$ be its largest Hodge substructure of types
$(-1,0),(0,-1)$, the sum of all such substructures.
Write $V^{\rm tr}=V/L(V)$. This construction is functorial,
and on polarizable pure structures it commutes with passage to
quotients by substructures of $L(V)$, by semisimplicity.

For $V=H^{2c-1}(X,\mathbb Q)(c)$ the rational Abel--Jacobi map
followed by projection to $J_{\mathbb Q}(V^{\rm tr})$ kills
algebraically trivial cycles. Indeed such cycles are generated by
differences of fibers of correspondences from smooth projective curves.
A correspondence from a curve $D$ sends the Abel--Jacobi class of a
degree-zero divisor through the Hodge map
$H^1(D)(1)\to V$, with image in $L(V)$.
This functoriality follows also by integrating over a bounding chain:
the correspondence carries a path joining the two points to a chain
bounding the difference of fibers, and integration pairs pushforward
with pullback. We can likewise first project to a Hodge summand of $V$
and then divide by its level-one part. We will detect independence in
these quotients.

We recall two facts about the variations used below.
For a family of fiberwise homologically trivial algebraic cycles in a
smooth projective family $f:X\to S$, on a dense smooth open we have an
admissible extension of the unit by $R^{2c-1}f_*\mathbb Q(c)$
representing the fiber Abel--Jacobi classes
\cite[Proposition~9 and the following discussion]{ChAJ}.
Indeed shrink so that the cohomologies for the complement of the
support $Y$ and the support sequence are variations with base change.
This follows by stratification and the geometric mixed Hodge module
formalism. In localization the term following $R^{2c-1}f_*\mathbb Q(c)$
is the corresponding cohomology of $X\setminus Y$. Its boundary
maps onto the \emph{kernel} of the map from degree-$2c$ cohomology
with supports to ambient cohomology. By semipurity the preceding
support group vanishes, and in degree $2c$ the twisted support group
is generated freely by the codimension-$c$ components of each fiber
of the support. Indeed one can delete the singularities and pairwise
intersections of these components, of codimension at least $c+1$,
by the support sequence and induction on dimension, and then apply
the Thom isomorphism on the remaining smooth strata.
Pull back along the section of the kernel given by the cycle.
The difference of a rational lift and a lift in $F^0$ computes
the extension in $J_{\mathbb Q}(V)$. This is the localization
description of the Deligne cycle class
\cite[Theorem~7.11 and \S\S7.12--7.14]{EVAJ}, equivalent up to
sign convention to integration over a bounding chain by
\cite[Lemma~1.22]{JanAJ}.
The construction has a lattice after clearing denominators and
removing torsion. Projections used below are rational morphisms of
variations and preserve admissibility, with the image lattice.

On the underlying rational local systems the class of this extension
is, up to sign, the first Leray component of the Betti cycle class in
$H^1(S,R^{2c-1}f_*\mathbb Q(c))$
\cite[proof of Theorem~89]{KerrP}. To see the identification, take
a global relative singular cocycle for $(X,X\setminus Y)$
representing the cycle. On contractible trivializing opens choose
ambient primitives, which exist by fiberwise vanishing.
On the complement of the support the primitives are closed and
lift the support section by localization.
Differences on overlaps are ambient cocycles, representing at once
the extension cocycle and the first Leray class. This description is
compatible with projection. Shrinking further preserves a nonzero
extension class because the induced map of fundamental groups is
surjective.

We will use the following immediate consequence of
Theorem~\ref{thm:all}. On any smooth irreducible base $S$ as there,
\begin{equation}\label{eq:cycle-exception}
      \{x\in S(\mathbb C):d(x)<e(S)\}
      \quad\text{is contained in a proper closed subset of }S.
\end{equation}
Enlarge $x$ to an irreducible closed $Z$ of maximal dimension among
those containing $x$ with $e(Z)\le d(x)$. This is a proper $e$-optimum.

In fact for the applications here Theorem~\ref{thm:pg} already
suffices. All the algebraic families, cycles and finite covers used
to define our variations can be taken over $\overline{\mathbb Q}$.
We may shrink the bases there, taking smooth projective
compactifications with relative normal crossings boundary for the
smooth open families. By localization as above, the joint variations
are Hodge subquotients of sums of cohomologies of smooth families,
including the open complements, with Tate twists. These larger
systems admit path-geometric presentations with unit anchor
\cite[Definition~6.7, p.~25 and Proposition~10.1]{OAI}.
Indeed, on the generic fiber take an affine-space bundle with affine
total space by Jouanolou's construction, multiplying by an affine
space if necessary. Pullback preserves cohomology. Cut by general
affine hyperplanes down to the desired cohomological degree, with
injective restriction in that degree by affine Lefschetz.
Spreading out the maps after shrinking gives the injections in
all three realizations as in \cite[\S2.2]{Goel26}. Products use the
direct sum of the pullbacks. Now use Lemma~\ref{lem:increment}
for the Hodge subquotients. This alternative requires no arithmetic
realization of a varying choice of isogenies or of the quotients
$V^{\rm tr}$ at individual points. Moreover, one may take the
exceptional set in \eqref{eq:cycle-exception} over
$\overline{\mathbb Q}$ in these applications. Indeed every
proper optimum for the subquotient is a proper optimum for
the ambient list by Lemma~\ref{lem:increment}. The union of
\emph{all} proper optima for that list is defined over
$\overline{\mathbb Q}$ by Theorem~\ref{thm:pg}.

Here is the group calculation used to apply \eqref{eq:cycle-exception}.
Suppose the tuple consists of pure polarizable structures, including
the Tate line, and extensions $E_i$ of the unit by pure weight $-1$
structures $V_i$ built from the pure structures.
The joint Mumford--Tate group surjects onto the pure group. The kernel
acts by translations on lifts of $1$ in the $E_i$, hence embeds in
$\bigoplus_i V_i$ as an additive subgroup. Its Lie algebra $N$ is
a Hodge substructure by conjugation. By strictness on Lie algebras
\cite[Lemma~6.2]{OAI}, its contribution to $d$ is
$\dim N-\dim F^0 N_{\mathbb C}=\frac12\dim N$.
If a surjective Hodge map $u:\bigoplus_i V_i\to W$ sends the tuple
of extension classes to zero in $J_{\mathbb Q}(W)$, then
$N\subseteq\ker u$. Indeed pull back the sum of extensions along
the diagonal unit and push out by $u$. A rational Hodge splitting
of the result is fixed by the joint group, so every translation
vanishes after applying $u$. This reasoning only needs a Hodge
morphism at the point in question.

\subsection{The level-one summands of the primitive cube}
For a principally polarized abelian variety $A$ of dimension $g\ge3$
put $H=H^1(A,\mathbb Q)$, $V=(\bigwedge^3_{\rm prim}H)(2)$ and
\[
 a=\frac{g(g+1)}2,\qquad
 b=\frac12\left(\binom{2g}{3}-2g\right),\qquad
 l=\frac12\dim L(V).
\]
Thus $a$ is the dimension of Siegel space and $2b=\dim V$.
Write $t$ for the flag-orbit dimension for $H$ at $A$.

\begin{lemma}\label{lem:cycle-level}
One has $b-l\ge\binom g3+(g-2)t$, in particular $b-l\ge t+1$.
\end{lemma}
\begin{proof}
Undo the twist, write $B=H^{1,0}$, and identify $H^{0,1}=B^\vee$
using the polarization. The $(3,0)$ and $(2,1)$ spaces of the
primitive cube are respectively
\[
 P=\bigwedge^3 B,\qquad
 K=\ker\left(\bigwedge^2B\otimes B^\vee\longrightarrow B\right),
\]
where the arrow is contraction. In particular $\dim K=(g-2)a$.
The infinitesimal action on the cube gives a map
\[
        F:R\otimes P\longrightarrow K,\qquad
        R=\operatorname{Sym}^2 B^\vee .
\]
Indeed $R$ is the $(-1,1)$ part of the symplectic Lie algebra,
acting by sending $B$ to $B^\vee$ and killing $B^\vee$. Its action
preserves primitivity. The map is nonzero, as seen by applying the
square of the first dual basis vector to the first three basis
vectors wedged together.

Equip $B$ with a Hermitian metric and all spaces with induced
metrics. The map $F$ is equivariant for the unitary group of $B$.
Both $R$ and $K$ are irreducible: for $K$ replace $B^\vee$ by
$\bigwedge^{g-1}B\otimes\det(B)^{-1}$ and use the exterior Pieri
rule. The two partitions before the determinant twist are
$(2,1^{g-1})$ and $(2,2,1^{g-3})$, the first giving the contraction
quotient. Thus $FF^*=c\,\mathrm{Id}_K$ for some $c>0$.
The partial trace of $F^*F$ over $P$ is scalar on $R$ and its
trace is $c\dim K$.

Let $T\subset R$ be the $(-1,1)$ part of the Mumford--Tate Lie
algebra of $H$, of dimension $t$. For the orthogonal projection
$p_T$ the operator $F(p_T\otimes 1)F^*$ lies between $0$ and
$c\,\mathrm{Id}_K$ and has trace $c(\dim K)t/a$.
Its image therefore has dimension at least $(g-2)t$.
The Hodge complement of $L(V)$ in $V$ is stable under the
Mumford--Tate group of $H$. Untwisted it contains $P$, hence its
$(2,1)$ part contains $F(T\otimes P)$. Counting the two Hodge
pieces on this side of the middle and using symmetry proves the claim.
\end{proof}

\subsection{Independence of transported Ceresa classes}
Work on a connected full-level cover of $\mathcal M_g$, with level
at least three. Use $H$ for the first cohomology of the universal
curve and take $V$ as in Lemma~\ref{lem:cycle-level}.
The Ceresa normal function gives an extension of the unit by $V$
\cite[\S\S5--6]{Hain93}, \cite[\S4.1]{KerrTayou}. We explain both
the quotient convention and the required geometric realization.

The coefficient for the Abel--Jacobi class of one-cycles on $A$ is
canonically $H_3(A,\mathbb Q)(-1)$ by duality, hence
$\bigwedge^3 H_1(A,\mathbb Q)(-1)$. The polarization identifies
this with $\bigwedge^3 H(2)$, whose quotient by the polarization
copy of $H(1)$ identifies with $V$. This is the base-point independent
quotient for the normal function \cite[\S6]{Hain93}.
Alternatively one may work after taking a multisection of the universal
curve, finite \'etale over a dense open. Use the difference of the two
Abel images with respect to this section and apply the support
construction above, followed by primitive projection. It gives
the pullback of the same normal function. On the level of cycles
translations preserve algebraic equivalence, so any choices of
base points give the asserted classes.

For monodromy, the pure image has finite index in the integral
symplectic group. On the Torelli subgroup the translation map of the
normal function is twice the Johnson homomorphism
\cite[Proposition~6.3]{Hain93}, which spans the whole primitive
quotient by \cite[Theorem~5.1]{Hain93}. Geometrically, sweeping the
embedded curve around a Torelli loop gives the Johnson class
\cite[Proposition~5.2]{Hain93}, and inversion acts by $-1$ on
third homology. Passing to finite index and shrinking the base
leave the connected algebraic monodromy unchanged.

Let $S$ denote the resulting smooth base of dimension $3g-3$.
On $S^m$ take the joint variation of the $m$ copies of $H$, their
Ceresa extensions and a Tate line. Connected monodromy is contained
in the generic Mumford--Tate group \cite[Lemma~6.3]{OAI}.
The independent factors of the fundamental group give all $m$
symplectic groups and all $m$ translation spaces. The matching
upper bounds follow from the polarizations and the extension diagrams.
Consequently
\[
 d(S^m)=m(a+b),\qquad e(S^m)=m(a+b-3g+3)\ge mb.
\]
Here $a-3g+3=(g-2)(g-3)/2$.

Consider a tuple $x$ admitting isogenies as in the theorem.
The induced rational Hodge isomorphisms identify all first homologies.
Hence the pure group acts diagonally and its flag dimension is $t$
for the first Jacobian. Although the isogenies can change the
polarizations, the quotient
\[
             W=\left(\bigwedge^3 H_1(A,\mathbb Q)(-1)\right)^{\rm tr}
\]
is intrinsic. Every polarization copy removed above is of level
one, so each $V_i$ surjects onto $W$ by the corresponding pushforward
and $\dim W=2(b-l)$, using $l$ from the first Jacobian.
The projected Abel--Jacobi classes of the pushed cycles are the
images in $J_{\mathbb Q}(W)$ of the $m$ extension classes.

A dependence gives a surjection $\bigoplus_i V_i\to W$ annihilating
the tuple of extensions, by taking a linear combination of these
surjections with at least one nonzero coefficient. Thus
\[
 d(x)\le t+mb-(b-l)\le mb-1<e(S^m)
\]
by Lemma~\ref{lem:cycle-level}. Equation~\eqref{eq:cycle-exception}
gives one exceptional set for all these choices. The map
$S^m\to\mathcal M_g^m$ is finite surjective over a dense open after
shrinking. The closure of the image of the exceptional set, together
with the complement of that open, is proper by dimension. All these images and closures may be taken over the algebraic
numbers by the preceding observation. This proves the first
assertion, with independence already in $J_{\mathbb Q}(W)$.

\subsection{Every abelian threefold}
First suppose $A$ is principally polarized over $\mathbb C$.
Fix a prime $p$. Its polarized isogeny class using only isogenies
of $p$-power degree is dense in $\mathcal A_3$. Indeed
$\operatorname{Sp}_6(\mathbb Z[1/p])$ is dense in
$\operatorname{Sp}_6(\mathbb R)$: the closure contains all real
one-parameter root groups, which generate the real symplectic group.
Act on a lift to Siegel space. Multiplying each rational matrix
or its inverse by a large power of $p$ clears denominators and
gives an isogeny to $A$ with polarization multiplier a power of $p$.

By Torelli and equality of dimensions the genus-three Torelli map is
dominant. The image of every nonempty open contains a nonempty
open, so the curves admitting such isogenies are Zariski dense
in $\mathcal M_3$. Their $m$-fold product is dense for every $m$.
Choose a tuple outside $B_{3,m}$. This gives arbitrarily many
independent classes. Here $W$ is the unique simple level-three
summand up to isomorphism: each such summand uses a nonzero part
of the one-dimensional $(3,0)$ space before twisting. No algebraic
projector onto $W$ is needed.

Any abelian threefold is isogenous to a principally polarized one
by quotienting by a maximal isotropic subgroup of a polarization
kernel. Compose the isogenies with a fixed isogeny back to the
original threefold. The first assertion applies to these composites
as well.

\subsection{The symmetric fifth}
We spell out the input from the Fano surfaces of Rudd. On
$U=\mathbb P^1\setminus\{0,\infty,5,-27\}$ over $\mathbb Q$
there is an elliptic scheme $R$ with
\[
                  j(R_t)=(t+27)(t+3)^3/t .
\]
Use the smooth projective family of surfaces $D\to U$ obtained
from the two markings $s^2=t$, and the two maps
$h_1,h_2:D\to R^5$ with $h_2=[-1]\circ h_1$ of
\cite[\S3.1, Proposition~4.2 and the subsequent construction]{RuddE}.
Here and below $R^5$ means a fiber power. Put
\[
         Z=\tfrac12(h_{1*}[D]-h_{2*}[D]),\qquad
         V=\operatorname{Sym}^5 R^1 f_*\mathbb Q(3),
          \quad f:R\longrightarrow U.
\]
The fibers of $Z$ are homologically trivial since inversion acts
trivially in degree six. Project the Abel--Jacobi extension of $Z$
to $V$ by $\Pi_R$, working on a dense open as needed. Its underlying
extension class is nonzero. Indeed the projected first Leray class
is exactly the rationalization of $\eta$ in
\cite[Definition~5.3]{RuddE}. The operator $P$ there and $\Pi_R$
agree on fiber cohomology in degree five: both first select the
five $H^1$ factors, then apply the signed permutation average
\cite[\S5.2]{RuddE}, \cite[(1) and Lemma~B.8]{RuddD}.
This is all that is needed on the Leray graded piece.
By \cite[Theorem~5.5]{RuddE}, $\eta$ is nonzero in a free
$\mathbb Z[1/30]$-module. This input uses the computer-assisted
nonvanishing at $23$ of \cite[Theorem~C.1 and Corollary~C.2]{RuddD}
via \cite[Propositions~4.11 and 5.4]{RuddE}. The restrictions on
the target $j$ in \cite[Theorem~1.1]{RuddE} do not enter this
family statement.

The nonconstant $j$ gives connected algebraic monodromy
$\operatorname{SL}_2$ on first cohomology. Indeed after finite
level the map to a modular curve is dominant and generically
finite, hence has finite-index image on fundamental groups.
The rank-six coefficient $V$ is irreducible under this group.
The kernel of the connected joint monodromy on first cohomology
is a translation subspace of $V$. If it vanished, the connected
monodromy would be reductive and the extension of local systems
would split after passing to finite index. Restriction on rational
first cohomology is injective by transfer, contradicting the
nonvanishing above. Hence the full translation group occurs.

Write $U'$ for our dense smooth open. On $(U')^m$ take the joint
variation as before, now with the elliptic first cohomologies,
these extensions and the Tate line. Thus $d((U')^m)=4m$ and
$e((U')^m)=3m$. For a tuple of elliptic curves isogenous to one
elliptic curve $E$ put
\[
       V_E=\operatorname{Sym}^5 H^1(E,\mathbb Q)(3),
       \qquad W=V_E^{\rm tr}.
\]
Again the pure group is diagonal. In the non-CM case its flag
dimension is one and $W=V_E$ by irreducibility under
$\operatorname{SL}_2$. In the CM case its flag dimension is zero,
and $\dim W\ge2$ from the extreme Hodge types. Here we used the
usual elliptic dichotomy: the connected Hodge group in
$\operatorname{SL}_2$ is reductive and contains the Hodge circle,
so is either $\operatorname{SL}_2$ or a torus, the latter precisely
when the rational Hodge endomorphisms contain an imaginary quadratic
field.

For each isogeny $f_i:R_{t_i}\to E$ transport the cycle
$\Pi_{R_{t_i}}Z_{t_i}$ by $(f_i^{\times5})_*$ and apply $\Pi_E$.
On the symmetric fifth coefficient the resulting map is an
isomorphism, since the isogeny acts invertibly on rational first
cohomology and the product pushforward commutes with permutations
and respects the K\"unneth summands. A relation in $J_{\mathbb Q}(W)$
would therefore give
\[
 d(x)\le
 \begin{cases}
     1+3m-3 &\text{in the non-CM case},\\
     3m-1 &\text{in the CM case}.
 \end{cases}
\]
Both are less than $3m$. By \eqref{eq:cycle-exception} all such
tuples lie in a proper closed subset. For fixed $E$, parameters with
$R_t$ isogenous to $E$ are dense in $U'$ by the same symplectic
orbit argument in dimension one and dominance of $j$. Their powers
therefore give arbitrarily many independent projected cycles.

\subsection{Fields of definition}
For the last two assertions descend the target and polarization
to a finitely generated subfield $K$ of the given algebraically
closed field $k$, take its algebraic closure $\overline K$ in $k$,
and embed $\overline K$ in $\mathbb C$. The isogenies used above
can be taken over $\overline K$. Indeed finite subgroups are
defined there, so the quotients of the target and the inverse
isogenies up to multiplication are defined there as well.
In the threefold construction the polarized sources descend by the
polarized isogenies, and the curves descend by quasi-finiteness of
Torelli. Polarized identifications descend since their isomorphism
schemes are finite. We can choose base points over $\overline K$.
In the fifth-power construction the parameters descend by the
nonconstant rational formula for $j$, and the cycles are defined
over $\overline K$ by construction. Isomorphisms of elliptic curves
preserving the origins descend as well.

Any relation modulo algebraic equivalence after extension to $k$
would be witnessed by finitely many cycles, families and rational
equivalences over a finitely generated extension of $\overline K$.
Embedding this field in $\mathbb C$ over $\overline K$ contradicts
the independence just proved. This completes the proof of
Theorem~\ref{thm:cycles}.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}